\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Large steps in convergent products of nonexpansive maps},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\dist}{\operatorname{dist}}

\begin{document}
\title{Large steps in convergent products of nonexpansive maps}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematical arguments, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex developed the initial results on finite families and ordinal ranks.
Anthropic's Claude extended them, proved the triangular convergence theorem and wrote the first manuscript.
Codex reviewed the proofs, revised the text and extended the construction near the identity to all finite exponents with uniform bounds on the variation of powers.
Both systems searched the literature.
Lean checks one implication for a single trajectory in Corollary 1.3.
The proofs have not been independently refereed.}

\begin{abstract}
    Suppose that every infinite product of maps from a family of nonexpansive self-maps of a complete metric space converges at $x$.
    For a finite family the orbit of $x$ is relatively compact and, for each $\varepsilon>0$, all trajectories from its closure have a common bound on the number of disjoint steps of size at least $\varepsilon$.
    The bound also exists for infinite families if the orbit is relatively compact.
    For any $\eta>0$ the bound can fail for two piecewise linear maps of an interval with Lipschitz constants at most $1+\eta$, even when all products converge at $x$.
    For arbitrary families we define an ordinal rank of large steps.
    On an invariant set of density at most an infinite cardinal $\kappa$ where all products converge, one ordinal below $\kappa^+$ bounds the ranks at all points and scales.
    Every ordinal below $\kappa^+$ occurs for commuting square-zero contractions on a Hilbert space.
    For $1\le p<\infty$, all products of triangular contractions with nonnegative diagonal on $\ell_p(J)$ converge strongly exactly when $J$ is well-ordered.
    For each such $p$ we obtain arbitrarily high countable ranks for sequences of linear contractions approaching the identity at any prescribed rate.
    All their products converge strongly, and the powers of each individual contraction have total variation at most four in operator norm.
\end{abstract}

\maketitle

\section{Introduction}

Let $(X,d)$ be a complete metric space and let $\A$ be a family of nonexpansive maps $X\to X$, that is, maps with Lipschitz constant at most one.
A \emph{trajectory} of $\A$ from $x\in X$ is a finite or infinite sequence
$$
    x_0=x,\qquad x_{n+1}=A_{n+1}x_n,\qquad A_{n+1}\in\A,
$$
where the maps are chosen freely at each step.
We study families for which every infinite trajectory from $x$ converges.
There need not be a common rate of convergence, since even a single change can be delayed arbitrarily by inserting identity maps.
A weaker uniform statement would bound the number of large steps.
We say that a trajectory \emph{makes $N$ steps of size $\varepsilon$} if there are times
$$
    m_1<n_1\le m_2<n_2\le\cdots\le m_N<n_N
    \quad\text{with}\quad d(x_{m_i},x_{n_i})\ge\varepsilon .
$$
This is the convention for $\varepsilon$-fluctuations used by Avigad and Rute \cite{AvRu2015}.
Towsner \cite[Definition~2.6]{To2019Jumps} counts $K$ selected terms whose consecutive distances are at least $\varepsilon$, giving $K-1$ steps in our sense.
Conversely, $N$ such steps give $N+1$ selected terms at threshold $\varepsilon/2$.
Start at $x_0$ and take from each pair an endpoint at distance at least $\varepsilon/2$ from the last term chosen.
The triangle inequality guarantees such a choice, and the indices strictly increase.
Each convergent sequence makes finitely many of them for every $\varepsilon>0$.
The question is whether one bound serves all choices of maps.

\subsection{Finite families}
For a finite set of matrices the answer is known in a stronger form.
Vladimirov, Elsner and Beyn \cite[Theorem~5.1]{VlElBe2000} showed that if all products of a finite set of matrices converge at every vector, then every trajectory has total variation at most a constant times the norm of its starting vector.
They also showed that convergence follows if $x_{n+1}-x_n\to0$ along every trajectory.
Even convergence at a single $x$ gives their variation bound on the span of its orbit.
Indeed, prefixing an arbitrary product by a finite word gives convergence at every point of the orbit.
Linearity gives convergence throughout its span, to which we may restrict the matrices.
In a metric space the variation can be infinite even for one map.
On the set $\{(-1)^n/n:n\ge1\}\cup\{0\}$, the map sending each point to the next one and fixing $0$ is nonexpansive, and the orbit of $-1$ has infinite length.
The number of large steps is nevertheless controlled.
Write $\overline{\A x}$ for the closure of the set of all points on trajectories from $x$, including $x$.

\begin{theorem}\label{thm:finite}
    Let $\A$ be a finite family of nonexpansive self-maps of a complete metric space, and suppose that every infinite trajectory from $x$ converges.
    Then $\overline{\A x}$ is compact, and for every $\varepsilon>0$ there is $N$ such that no trajectory starting in $\overline{\A x}$ makes more than $N$ steps of size $\varepsilon$.
\end{theorem}

Compactness of the space is not assumed, and convergence is assumed only from the single point $x$.
The second conclusion does not require finiteness once compactness is known.

\begin{theorem}\label{thm:compact}
    Let $\A$ be any family of nonexpansive self-maps of a complete metric space, and let $Y$ be a nonempty totally bounded set with $A(Y)\subset Y$ for $A\in\A$.
    If all infinite trajectories starting in $Y$ converge, then for each $\varepsilon>0$ there is $\delta>0$ such that
    \begin{equation}\label{eq:noreturn}
        \begin{gathered}
            \text{the endpoints of every finite trajectory in $Y$ that makes}\\
            \text{a step of size $\varepsilon$ are at distance at least $\delta$.}
        \end{gathered}
    \end{equation}
    Consequently a trajectory in $Y$ makes at most $P(Y,\delta)-1$ steps of size $\varepsilon$, where $P(Y,\delta)$ is the largest cardinality of a subset of $Y$ with mutual distances at least $\delta$.
\end{theorem}

For example, the orthogonal projections of $\R^2$ onto the lines $\{y=kx\}$, $k=1,2,\ldots$, and onto $\{x=0\}$ have convergent products but trajectories of infinite length \cite[p.~11]{VlElBe2000}.
Theorem \ref{thm:compact} shows that the number of steps of size $\varepsilon$ is still bounded on each ball.
For finite families we obtain a metric analogue of the equivalence from \cite{VlElBe2000}.

\begin{corollary}\label{cor:equiv}
    Let $\A$ be a finite family of nonexpansive self-maps of a complete metric space $X$ and let $x\in X$.
    The following are equivalent.
    \begin{enumerate}
        \item Every infinite trajectory from $x$ converges.
        \item Every infinite trajectory from $x$ has a cluster point and satisfies $d(x_n,x_{n+1})\to0$.
        \item For every $\varepsilon>0$ the numbers of steps of size $\varepsilon$ are uniformly bounded over all trajectories starting in $\overline{\A x}$.
    \end{enumerate}
\end{corollary}

On a compact space the cluster point condition is automatic.
If (1) holds for every $x$ in such a space, Theorem \ref{thm:compact} gives one bound for all starting points.

The Lipschitz bound one is optimal in Theorem \ref{thm:finite}.

\begin{proposition}\label{prop:lipschitz}
    For every $\eta>0$ there are two piecewise linear self-maps of $[-1,2]$ with Lipschitz constants $1$ and $1+\eta$ and a point $x$ such that every infinite trajectory from $x$ converges, while the number of steps of size $1$ made by trajectories from $x$ is unbounded.
\end{proposition}

\subsection{Infinite families and ordinals}
For infinite families we measure the freedom that remains after each large step.
Let $Y\subset X$ be a closed set with $A(Y)\subset Y$ for $A\in\A$, and suppose that all infinite trajectories from points of $Y$ converge.
If they converge from one point $x$, one can take $Y=\overline{\A x}$, by Lemma \ref{lem:basic} below.
For $z,w\in Y$ write $z\succ_\varepsilon w$ if some finite trajectory from $z$ to $w$ makes at least one step of size $\varepsilon$.
By the same lemma $\succ_\varepsilon$ has no infinite descending chain on $Y$.
Hence there is a unique ordinal-valued function
$$
    r_\varepsilon(z)=\sup\{r_\varepsilon(w)+1:z\succ_\varepsilon w\},\qquad \sup\varnothing=0 .
$$
It does not depend on the choice of $Y\ni z$.
If $r_\varepsilon(z)$ is finite, it is the maximal number of steps of size $\varepsilon$ on trajectories from $z$.
The inequality $r_\varepsilon(z)\ge\omega$ means that this number is unbounded.
For example, $r_\varepsilon(z)\ge\omega+1$ precisely when one can make a step and still have no bound on the number of further steps from the point reached.
Towsner \cite{To2017Uniform} studies related ordinal hierarchies of uniform convergence for families of sequences, focusing on binary sequences.
Here every successor in the rank recursion is an actual state reached by a finite word, and all continuations start at that state.

\begin{theorem}\label{thm:density}
    Let $\kappa$ be an infinite cardinal.
    \begin{enumerate}
        \item Let $\A$ be any family of nonexpansive self-maps of a complete metric space and let $Y$ be a closed invariant set such that all infinite trajectories from points of $Y$ converge.
        If $Y$ has a dense subset of cardinality at most $\kappa$, then there is an ordinal $\beta<\kappa^+$ with $r_\varepsilon(z)<\beta$ for all $z\in Y$ and all $\varepsilon>0$.
        \item For every ordinal $\alpha<\kappa^+$ there are a Hilbert space of density at most $\kappa$, a commuting family of square-zero partial isometries for which every infinite product is eventually the zero operator, and a unit vector $e$ with $r_\varepsilon(e)=\alpha$ for $1<\varepsilon\le\sqrt2$.
    \end{enumerate}
\end{theorem}

If $\A$ is separable for pointwise convergence, for instance compact for uniform convergence, then each orbit is separable, and its ranks have a common countable bound.
Our next result shows that small perturbations of the identity already reach every countable level.
It rests on a convergence theorem which may be of independent interest.
We write $\N=\{1,2,\ldots\}$.
Let $J$ be a totally ordered set, let $1\le p<\infty$, and let $(e_i)_{i\in J}$ be the unit vector basis of the real or complex space $\ell_p(J)$.
We call a linear operator on this space \emph{positive} if it preserves coordinatewise nonnegativity.
Let $\T_J$ be the set of linear operators $T$ on $\ell_p(J)$ with $\|T\|\le1$ such that for every $i\in J$
$$
    Te_i=c_ie_i+w_i,\qquad c_i\ge0,\qquad w_i\in\overline{\operatorname{span}}\{e_j:j<i\}.
$$

\begin{theorem}\label{thm:triangular}
    Every infinite product $\cdots T_3T_2T_1$ of operators from $\T_J$ converges strongly if and only if $J$ is well-ordered.
\end{theorem}

No compactness, commutativity or uniformity in the operators is needed.
The assertion fails for the supremum norm in dimension two, see Remark \ref{rem:sup}.

\begin{theorem}\label{thm:identity}
    Let $\alpha$ be a countable ordinal and let $\theta_k>0$, $k\in\N$.
    For every $1\le p<\infty$ there are positive contractions $T_k$ on a separable $\ell_p(J)$ and a unit vector $e$ such that
    \begin{equation}\label{eq:powers}
        \|T_k-I\|\le\theta_k,\qquad
        \operatorname{rank}(T_k-I)\le2,\qquad
        \sum_{n=0}^\infty\|T_k^{n+1}-T_k^n\|\le4 .
    \end{equation}
    We have $T_k\to I$ in operator norm, every infinite product of the $T_k$ converges strongly, and
    $$
        r_\varepsilon(e)\ge\alpha\qquad(0<\varepsilon<2^{1/p}).
    $$
\end{theorem}

The powers are asymptotically regular uniformly in $k$ and on the unit ball.
Indeed, $\|T_k^{n+1}-T_k^n\|$ is nonincreasing in $n$ by contractivity, so it is at most $4/(n+1)$.
The rank measures what happens when we vary the operator.
Adjoining $I$ gives a norm compact family without changing convergence or the ranks.
Theorem \ref{thm:density} gives a common countable bound for any one such family, even as the starting point and the threshold vary.
On $\ell_1$ we can also require commutativity.

\begin{theorem}\label{thm:commuting}
    Let $\alpha$ be a countable ordinal and let $\theta_k>0$, $k\in\N$.
    There are commuting positive contractions $T_k$ on $\ell_1(\Lambda)$ with $\Lambda$ countable and a unit vector $e$ such that
    $$
        \|T_k-I\|\le\theta_k,\qquad T_k\to I\ \text{in norm},\qquad
        \sum_{n=0}^\infty\|T_k^{n+1}-T_k^n\|\le2 .
    $$
    Every infinite product of the $T_k$ converges strongly, and $r_\varepsilon(e)\ge\alpha$ for all $0<\varepsilon<2$.
\end{theorem}

\subsection{Context}
Convergence of products taken in arbitrary order has a long history.
Amemiya and Ando \cite{AmAn1965} proved weak convergence for finitely many projections in a Hilbert space.
Bruck \cite{Br1982Random}, Dye, Khamsi and Reich \cite{DyKhRe1991} and Lin \cite{Li1995Unrestricted} treated more general contractions, and norm convergence can fail already for three projections, see Kopeck\'a and Paszkiewicz \cite{KoPa2017}.
For metric spaces Khamsi and Louhichi \cite[Theorem~3.1]{KhLo2012} proved convergence when each map of a finite family occurs infinitely often, under projectivity and regularity assumptions on the maps and their fixed point sets.
Their proof also groups the maps into blocks containing all members of the family.
In Theorem \ref{thm:finite} we assume convergence for every choice of maps and ask what follows uniformly over all choices.
Sets of matrices with this property were studied by Daubechies and Lagarias \cite{DaLa1992} and by Beyn and Elsner \cite{BeEl1997}.
Compactness is also the source of the metastability bounds of Kohlenbach, Leu\c{s}tean and Nicolae \cite{KoLeNi2018} for Fej\'er monotone sequences.
In the sources available to us we did not find the statements proved below, but our search does not settle priority.

\section{Preliminaries on steps and ranks}

A \emph{word} is a finite sequence of maps from $\A$, applied from left to right in time.
The empty word is allowed.
For a word $s$ we write $sz$ for the endpoint of the corresponding trajectory from $z$.
Since every word acts as a nonexpansive map, trajectories with the same word from $z$ and $z'$ stay at distance at most $d(z,z')$ at all times.
In particular,
\begin{equation}\label{eq:perturb}
    \begin{gathered}
        \text{a step of size $\varepsilon$ on the trajectory of a word from $z$ gives, at the}\\
        \text{same times, a step of size $\varepsilon-2d(z,z')$ on its trajectory from $z'$.}
    \end{gathered}
\end{equation}

\begin{lemma}\label{lem:basic}
    Suppose that every infinite trajectory from each point of $O\subset X$ converges and that $A(O)\subset O$ for $A\in\A$.
    \begin{enumerate}
        \item Every infinite trajectory from each point of $\overline O$ converges.
        \item The relation $\succ_\varepsilon$ on $\overline O$ has no infinite descending chain.
        \item $r_\varepsilon(sz)\le r_\varepsilon(z)$ for each word $s$ and $z\in\overline O$.
        \item For $n\in\N$ we have $r_\varepsilon(z)\ge n$ if and only if some trajectory from $z$ makes $n$ steps of size $\varepsilon$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Let $z\in\overline O$ and $z'\in O$.
    For the same infinite sequence of maps, the oscillation at infinity of the trajectory from $z$ is at most $2d(z,z')$, because the trajectory from $z'$ converges.
    As $z'$ is arbitrary, the first trajectory is Cauchy.
    An infinite chain $z_0\succ_\varepsilon z_1\succ_\varepsilon\cdots$ would give, by concatenation, an infinite trajectory from $z_0$ with infinitely many steps of size $\varepsilon$.
    It would not be Cauchy, which contradicts (1).
    If $sz\succ_\varepsilon w$, then $z\succ_\varepsilon w$, so (3) holds.
    Finally, a trajectory with $n$ steps gives a chain of length $n$ and conversely, which proves (4) by induction.
\end{proof}

The rank can be computed for independent processes.
Recall that the natural sum $\alpha\oplus\beta$ is obtained by adding the coefficients of equal powers of $\omega$ in the Cantor normal forms, see \cite{Ca1942}.
It is commutative and strictly increasing in each argument.

\begin{lemma}\label{lem:natural}
    For all ordinals $\alpha,\beta$,
    $$
        \alpha\oplus\beta=\sup\bigl(\{(\alpha'\oplus\beta)+1:\alpha'<\alpha\}\cup\{(\alpha\oplus\beta')+1:\beta'<\beta\}\bigr).
    $$
\end{lemma}

\begin{proof}
    The right side is at most the left side by strict monotonicity.
    Let $\gamma<\alpha\oplus\beta$.
    At the largest exponent where the coefficients of $\gamma$ and $\alpha\oplus\beta$ differ, the coefficient of $\alpha\oplus\beta$ is larger, so $\alpha$ or $\beta$ has a positive coefficient there.
    By symmetry let it be $\alpha$.
    Decrease this coefficient of $\alpha$ by one and replace all lower terms of $\alpha$ by those of $\gamma$.
    The resulting $\alpha'$ satisfies $\alpha'<\alpha$ and $\alpha'\oplus\beta\ge\gamma$.
\end{proof}

\begin{proposition}\label{prop:product}
    For $i=1,2$ let $\A_i$ be a family of nonexpansive self-maps of a complete metric space $X_i$ with all infinite trajectories from $x_i$ convergent.
    On $X_1\times X_2$ with the maximum metric consider the maps $A\times\mathrm{id}$, $A\in\A_1$, and $\mathrm{id}\times B$, $B\in\A_2$.
    All infinite trajectories from $(x_1,x_2)$ converge, and
    $$
        r_\varepsilon(x_1,x_2)=r_\varepsilon(x_1)\oplus r_\varepsilon(x_2)\qquad(\varepsilon>0).
    $$
\end{proposition}

\begin{proof}
    After deleting repetitions caused by idle times, each coordinate of a trajectory is a trajectory of $\A_i$, finite or infinite.
    This gives convergence.
    Let $(z_1,z_2)\succ_\varepsilon(w_1,w_2)$.
    At the two times of a step of size $\varepsilon$, some coordinate has moved by at least $\varepsilon$, so $z_i\succ_\varepsilon w_i$ for this $i$.
    The rank of the other coordinate does not increase, by Lemma \ref{lem:basic}(3).
    Hence $r_\varepsilon(z_1)\oplus r_\varepsilon(z_2)$ strictly decreases along $\succ_\varepsilon$, and induction gives $r_\varepsilon(z_1,z_2)\le r_\varepsilon(z_1)\oplus r_\varepsilon(z_2)$.
    Conversely, for $\alpha'<r_\varepsilon(z_1)$ there is $w_1$ with $z_1\succ_\varepsilon w_1$ and $r_\varepsilon(w_1)\ge\alpha'$, and then $(z_1,z_2)\succ_\varepsilon(w_1,z_2)$.
    The same holds in the second coordinate.
    Induction on $r_\varepsilon(z_1)\oplus r_\varepsilon(z_2)$ and Lemma \ref{lem:natural} give the reverse inequality.
\end{proof}

For instance, two independent copies of a system of rank $\omega+1$ have rank $\omega\cdot2+2$, whereas the usual ordinal sum is $\omega\cdot2+1$.

\section{Relatively compact orbits and finite families}

The next proof uses that a trajectory which almost returns to its starting point can be repeated.

\begin{proof}[Proof of Theorem \ref{thm:compact}]
    Suppose that \eqref{eq:noreturn} fails for some $\varepsilon$.
    Then for each $k$ there are $y_k\in Y$ and a word $u_k$ such that $d(u_ky_k,y_k)\le2^{-k}$ and the trajectory of $u_k$ from $y_k$ makes a step of size $\varepsilon$.
    The closure $\overline Y$ is compact.
    Passing to a subsequence and relabeling, we may assume that $y_k\to z\in\overline Y$ and $d(y_k,z)\le2^{-k}$.
    Then
    $$
        d(u_kz,z)\le d(u_kz,u_ky_k)+d(u_ky_k,y_k)+d(y_k,z)\le3\cdot2^{-k}.
    $$
    Fix $K$ with $2^{-K}\le\varepsilon/48$ and apply $u_{K+1},u_{K+2},\ldots$ successively, starting from $z_K=z$.
    For $z_k=u_kz_{k-1}$ we get $d(z_k,z)\le d(z_{k-1},z)+3\cdot2^{-k}$, so $d(z_k,z)\le3\cdot2^{-K}\le\varepsilon/16$ for all $k\ge K$.
    Hence $d(z_{k-1},y_k)\le\varepsilon/16+2^{-k}<\varepsilon/8$.
    By \eqref{eq:perturb} the word $u_k$ makes a step of size $\varepsilon/2$ from $z_{k-1}$.
    We have constructed an infinite trajectory from $z\in\overline Y$ which is not Cauchy.
    This contradicts Lemma \ref{lem:basic}(1).

    Now let a trajectory in $Y$ make $N$ steps of size $\varepsilon$ at times $m_i<n_i$.
    Consider the $N+1$ points $x_{m_1},\ldots,x_{m_N},x_{n_N}$.
    Between any two of them the trajectory makes a step of size $\varepsilon$, so their mutual distances are at least $\delta$ by \eqref{eq:noreturn}.
    Thus $N+1\le P(Y,\delta)$.
\end{proof}

\begin{remark}
    Let $Y$ be compact and invariant under a family of maps whose generated semigroup $S$ is equicontinuous on $Y$.
    Then $d'(y,z)=\max\{d(y,z),\sup_{s\in S}d(sy,sz)\}$ is an equivalent metric on $Y$ for which the maps are nonexpansive.
    If all infinite trajectories in $Y$ converge, Theorem \ref{thm:compact} bounds the number of steps for $d'$, hence for $d\le d'$.
    For any set of matrices whose finite products are uniformly bounded and whose infinite products converge, we can take $Y$ to be the closure of the union of the images of a ball under all words, including the empty word.
\end{remark}

\begin{proof}[Proof of Theorem \ref{thm:finite}]
    By Theorem \ref{thm:compact} and Lemma \ref{lem:basic} it suffices to show that the orbit of $x$ is totally bounded.
    We use induction on the number of maps, for all spaces and starting points simultaneously.
    The case of no maps is trivial.
    We shall use the following observation.
    If $D$ is totally bounded and $\Phi$ is a family of nonexpansive maps such that $\Phi(y)=\{fy:f\in\Phi\}$ is totally bounded for each $y\in D$, then $\bigcup_{y\in D}\Phi(y)$ is totally bounded.
    Indeed, if $D_0$ is a finite $\rho$-net in $D$, then $\bigcup_{y\in D_0}\Phi(y)$ is totally bounded and is a $\rho$-net in the union.

    Let $O$ be the orbit of $x$, including $x$, and let $Y=\overline O$.
    This is a complete space, invariant under $\A$, and all infinite trajectories in $Y$ converge.
    Read a word in the order of application and cut it as soon as all maps from $\A$ have occurred since the last cut.
    Every word becomes a sequence of \emph{blocks} followed by a word over a proper subfamily of $\A$.
    A block consists of a word over $\A\setminus\{A\}$ followed by $A$, for some $A\in\A$.
    By the induction hypothesis, for every $y\in Y$ the images of $y$ under words over a fixed proper subfamily form a totally bounded set.
    Consequently the set $B(y)$ of images of $y$ under all blocks is totally bounded.

    Put $D_0=\{x\}$ and $D_i=\bigcup_{y\in D_{i-1}} B(y)$ for $i\ge1$.
    By the observation each $D_i$ is totally bounded.

    Let $F$ be the set of common fixed points of $\A$ in $Y$.
    If an infinite trajectory in $Y$ uses every map infinitely often, then its limit is in $F$ by continuity of the maps.
    In particular $F\ne\varnothing$.
    The distance to $F$ does not increase along trajectories.
    We claim that for every $\delta>0$ there is $N$ such that
    \begin{equation}\label{eq:blocks}
        \dist(b_N\cdots b_1x,F)<\delta\qquad\text{for all blocks }b_1,\ldots,b_N .
    \end{equation}
    Suppose this fails for $\delta$.
    For each $n$ choose blocks $b_1^n,\ldots,b_n^n$ with
    $$
        \dist(b_n^n\cdots b_1^nx,F)\ge\delta .
    $$
    Write $z_0^n=x$ and $z_i^n=b_i^nz_{i-1}^n$ for $1\le i\le n$.
    For fixed $i$ these points lie in $D_i$, whose closure in $Y$ is compact.
    Passing to a diagonal subsequence, we obtain $z_i^n\to z_i\in Y$ for every $i$.
    As $\dist(z_i^n,F)\ge\delta$ for $n\ge i$, we have $\dist(z_i,F)\ge\delta$.
    For each $i\ge1$ we have
    $$
        d(b_i^nz_{i-1},z_i)\le d(z_{i-1},z_{i-1}^n)+d(z_i^n,z_i)\to0 .
    $$
    Thus we can choose an actual block $c_i$ with $d(c_iz_{i-1},z_i)<\delta2^{-i-1}$.
    Put $y_0=x$ and $y_i=c_iy_{i-1}$.
    Then
    $$
        d(y_i,z_i)\le d(y_{i-1},z_{i-1})+d(c_iz_{i-1},z_i)<d(y_{i-1},z_{i-1})+\delta2^{-i-1},
    $$
    so $d(y_i,z_i)<\delta/2$ and $\dist(y_i,F)>\delta/2$ for every $i$.
    However, $(y_i)$ is a subsequence of an infinite trajectory from $x$ that uses every map infinitely often.
    It converges to a point of $F$, a contradiction.

    Given $\delta$, take $N$ from \eqref{eq:blocks}.
    Let $D$ be the set of images of $x$ under words with at most $N$ blocks.
    This set is totally bounded by the observation applied to $D_0\cup\cdots\cup D_N$ and the words over each of the finitely many proper subfamilies.
    If a word has more than $N$ blocks, let $p$ be the point reached after $N$ blocks and choose $f\in F$ with $d(p,f)<\delta$.
    The endpoint $q$ satisfies $d(q,f)\le d(p,f)$, so $d(q,p)<2\delta$.
    Thus $D$ is a $2\delta$-net in $O$.
    Since $\delta$ was arbitrary, $O$ is totally bounded.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:equiv}]
    By Theorem \ref{thm:finite}, (1) implies (3).
    The converse follows from the Cauchy criterion, and (1) clearly implies (2).
    Assume (2) and let $(x_n)$ be an infinite trajectory from $x$.
    Discarding an initial part, we may assume that every map which is used is used infinitely often.
    Let $\mathcal B$ be the set of these maps and let $z$ be a subsequential limit of $(x_n)$.
    Suppose that $z$ is not fixed by all of $\mathcal B$.
    Let $\gamma>0$ be the least of the numbers $d(Az,z)$ with $A\in\mathcal B$ and $Az\ne z$.
    There are arbitrarily large $n$ with $d(x_n,z)<\gamma/4$.
    Let $m\ge n$ be the first time at which a map $A\in\mathcal B$ with $Az\ne z$ is applied.
    Between $n$ and $m$ all maps fix $z$, so $d(x_m,z)<\gamma/4$, and
    $$
        d(x_{m+1},x_m)\ge d(Az,z)-2d(x_m,z)>\gamma/2 .
    $$
    This contradicts (2).
    Hence $\mathcal B$ fixes $z$, the distances $d(x_n,z)$ are nonincreasing, and $x_n\to z$.
\end{proof}

The proof of (2)$\Rightarrow$(1) shows more.
For a finite nonexpansive family, a single trajectory with a cluster point converges as soon as its successive distances tend to zero.
The cluster point hypothesis cannot be omitted.
On the closed set of partial sums $h_n$ of the harmonic series the shift $h_n\mapsto h_{n+1}$ is nonexpansive, has vanishing successive distances and has unbounded orbits.

\begin{remark}
    The bound in Theorem \ref{thm:finite} depends on $\varepsilon$ in an arbitrary way, even for one map on a compact subset of the line.
    Let $(a_n)$ be a strictly decreasing convex sequence with limit zero, and map $(-1)^na_n$ to $(-1)^{n+1}a_{n+1}$ and $0$ to $0$.
    The distance between two points is $a_n+a_m$ or $|a_n-a_m|$, according to the parity of $n-m$, and neither increases under the map.
    The trajectory makes at least as many steps of size $\varepsilon$ as there are $n$ with $a_n\ge\varepsilon$, and $a_n$ can tend to zero as slowly as desired.
    There is also no uniformity over starting points when $\overline{\A x}$ is replaced by a noncompact set.
    For the backward shift on $\ell_2$, all trajectories converge to zero, and the trajectory from the $n$th unit vector makes $n$ steps of size $1$.
\end{remark}

\begin{proof}[Proof of Proposition \ref{prop:lipschitz}]
    Put $q=1+\eta$ and $u_+=\max\{u,0\}$.
    On $[-1,2]$ define
    $$
        a(t)=
        \begin{cases}
            t & t\le1,\\
            (t+1)/2 & t>1,
        \end{cases}
        \qquad
        b(t)=
        \begin{cases}
            -\operatorname{sgn}(t)(q|t|-\eta)_+ & t\le1,\\
            t-2 & t>1 .
        \end{cases}
    $$
    The maps are continuous, with maximum absolute slopes $1$ and $q$, respectively.
    Start at $x=2$.
    If only $a$ is used, then $a^n x=1+2^{-n}\to1$.
    Suppose the first use of $b$ follows $n$ uses of $a$.
    The trajectory then lies in $[-1,1]$, where $a$ is the identity.
    After the $k$th use of $b$ its value is
    $$
        (-1)^k(1-q^{k-1}2^{-n})_+,\qquad k\ge1 .
    $$
    This follows by induction since each use of $b$ multiplies the deficit from unit modulus by $q$, up to a maximum deficit of one.
    Thus the trajectory is eventually constant, reaching zero if $b$ occurs infinitely often.
    Given $M\ge1$, take $n$ with $q^{M-1}2^{-n}\le1/2$.
    Applying $b$ successively $M$ times after $a^n$ gives alternating signs and moduli at least $1/2$, hence $M$ steps of size $1$.
    The starting point matters here, since $b$ interchanges $1$ and $-1$.
\end{proof}

\section{The bound by density and its sharpness}

\begin{proof}[Proof of Theorem \ref{thm:density}(1)]
    Let $E\subset Y$ be dense with $|E|\le\kappa$.
    Fix $\varepsilon>0$ and put $\eta=\varepsilon/8$.
    On $E\times\{2,3,\ldots\}$ write $(e,k)\to(e',k+1)$ if there is a word $s$ whose trajectory from $e$ makes a step of size $\varepsilon/2$ and for which $d(se,e')<\eta2^{-k}$.
    There is no infinite chain $(e_0,k)\to(e_1,k+1)\to\cdots$.
    Otherwise let $s_0,s_1,\ldots$ be the corresponding words and apply them successively from $e_0$.
    By nonexpansiveness the point reached after $s_0,\ldots,s_{i-1}$ has distance at most $\sum_{m\ge2}\eta2^{-m}=\eta/2$ from $e_i$.
    By \eqref{eq:perturb} the word $s_i$ then makes a step of size $\varepsilon/2-\eta>0$.
    This contradicts convergence of the trajectory.

    Hence $\to$ is well-founded.
    Let $\rho$ be its rank function.
    Its range is an initial segment of the ordinals.
    Indeed, if an ordinal $\xi$ is missing, a point of least rank above $\xi$ would have all its successors of rank below $\xi$, which is impossible by the rank recursion.
    Thus the range is an ordinal $\beta_\varepsilon$ of cardinality at most $\kappa$.
    We show that
    \begin{equation}\label{eq:compare}
        d(z,e)<\eta2^{-k-1}\quad\Longrightarrow\quad r_\varepsilon(z)\le\rho(e,k)
    \end{equation}
    by induction on $\rho(e,k)$.
    Let $z\succ_\varepsilon w=sz$, where the trajectory of $s$ makes a step of size $\varepsilon$.
    Choose $e'\in E$ with $d(w,e')<\eta2^{-k-2}$.
    From $e$ the word $s$ makes a step of size $\varepsilon-2\eta\ge\varepsilon/2$, and $d(se,e')\le d(se,sz)+d(w,e')<\eta2^{-k}$.
    Therefore $(e,k)\to(e',k+1)$, and the induction hypothesis gives $r_\varepsilon(w)\le\rho(e',k+1)<\rho(e,k)$.
    This proves \eqref{eq:compare}.
    With $k=2$ and $e$ close to $z$ we obtain $r_\varepsilon(z)<\beta_\varepsilon$ for every $z\in Y$.
    Lowering the threshold enlarges the relation and can only increase the rank, by induction.
    Hence $\beta=\sup_{m\ge1}\beta_{1/m}$ works at every positive threshold.
    It has cardinality at most $\kappa$, as a countable union of sets of size at most $\kappa$.
\end{proof}

For the converse we use families of finite sets.
Let $\F$ be a family of finite subsets of a set $L$ that contains $\varnothing$ and all subsets of its members.
Assume that no infinite subset of $L$ has all its finite subsets in $\F$.
Then $\F$ contains no infinite strictly increasing sequence, and
$$
    \rho_\F(Q)=\sup\{\rho_\F(Q')+1:Q\subsetneq Q'\in\F\}
$$
is well defined.

\begin{lemma}\label{lem:families}
    For every ordinal $\alpha$ there is such a family $\F_\alpha$ with $\rho_{\F_\alpha}(\varnothing)=\alpha$ and $|\F_\alpha|\le\max\{|\alpha|,\aleph_0\}$.
\end{lemma}

\begin{proof}
    Let $\F_0=\{\varnothing\}$.
    Given $\F_\alpha$ on $L$, take a new point $c$ and put $\F_{\alpha+1}=\{Q,Q\cup\{c\}:Q\in\F_\alpha\}$ on $L\cup\{c\}$.
    The rank of $Q\cup\{c\}$ in $\F_{\alpha+1}$ is $\rho_{\F_\alpha}(Q)$, and downward induction on inclusion shows that the rank of $Q$ is $\rho_{\F_\alpha}(Q)+1$.
    If $\lambda$ is a limit ordinal, take $\F_\beta$, $\beta<\lambda$, on disjoint sets and let $\F_\lambda$ be their union.
    A nonempty $Q\in\F_\beta$ has the same supersets in $\F_\lambda$ as in $\F_\beta$, so the rank of $\varnothing$ in $\F_\lambda$ is $\sup_{\beta<\lambda}\beta=\lambda$.
    An infinite set with all finite subsets in the new family would yield one for an earlier family.
    The cardinality estimate is clear.
\end{proof}

Compact families of finite subsets of $\N$ with prescribed countable ranks, such as Schreier families, are common in Banach space theory.
We need only the elementary construction above, which also covers uncountable ordinals.

\begin{proof}[Proof of Theorem \ref{thm:density}(2)]
    Let $\F=\F_\alpha$ on $L$ and let $H=\ell_2(\F)$ with unit vectors $e_Q$.
    Its density is at most $\kappa$.
    We may add an unused letter to $L$ to make it nonempty.
    For $a\in L$ define
    $$
        N_ae_Q=
        \begin{cases}
            e_{Q\cup\{a\}}&\text{if }a\notin Q\text{ and }Q\cup\{a\}\in\F,\\
            0&\text{otherwise.}
        \end{cases}
    $$
    On the basis vectors which it does not annihilate, $N_a$ is injective with values in the basis, so it is a partial isometry.
    Clearly $N_a^2=0$.
    For $a\ne b$ both $N_aN_b$ and $N_bN_a$ send $e_Q$ to $e_{Q\cup\{a,b\}}$ if $a,b\notin Q$ and $Q\cup\{a,b\}\in\F$, and to zero otherwise, because $\F$ is closed under subsets.
    A product with a repeated letter vanishes by commutativity and the square-zero property.
    If all the letters of an infinite product are distinct, some finite subset of them lies outside $\F$.
    Once these letters have occurred, the product annihilates every basis vector, since no member of $\F$ can contain that subset.

    Let $1<\varepsilon\le\sqrt2$.
    Trajectories from $e_Q$ consist of vectors $e_{Q'}$ with $Q'\supset Q$ and possibly zeros at the end.
    A step of size $\varepsilon$ is possible only between distinct basis vectors.
    Thus $e_Q\succ_\varepsilon e_{Q'}$ exactly when $Q\subsetneq Q'\in\F$, and $e_Q\succ_\varepsilon0$ only if $Q$ has a proper superset in $\F$.
    Since $r_\varepsilon(0)=0$, induction gives $r_\varepsilon(e_Q)=\rho_\F(Q)$.
    For $e=e_\varnothing$ this is $\alpha$.
\end{proof}

If $\kappa$ is given, one may add coordinates annihilated by all $N_a$ to obtain a space of density exactly $\kappa$.

\section{Products of triangular contractions}

\begin{proof}[Proof of Theorem \ref{thm:triangular}]
    Write $E_{<i}=\overline{\operatorname{span}}\{e_j:j<i\}$.
    If $S,T\in\T_J$ have diagonal coefficients $c_i,c_i'$, then $STe_i\in c_ic_i'e_i+E_{<i}$, so $\T_J$ is a semigroup and diagonal coefficients multiply.
    For $S\in\T_J$ with $Se_i=ce_i+w$, $w\in E_{<i}$, contractivity gives $c^p+\|w\|^p\le1$, hence
    \begin{equation}\label{eq:almostfixed}
        \|Se_i-e_i\|\le(1-c)+(1-c^p)^{1/p}.
    \end{equation}

    Let $J$ be well-ordered.
    We show by induction on $i\in J$ that all infinite products from $\T_J$ converge at $e_i$.
    Suppose this holds for all $j<i$.
    By linearity, density and contractivity, all infinite products converge at every point of $E_{<i}$.
    Let $T_1,T_2,\ldots\in\T_J$ and write
    $$
        T_n\cdots T_1e_i=u_ne_i+w_n,\qquad w_n\in E_{<i}.
    $$
    The numbers $u_n$ are nonnegative and nonincreasing, being products of diagonal coefficients in $[0,1]$.
    Let $u$ be their limit.
    For $n\ge N$ put $S=T_n\cdots T_{N+1}$, so that
    \begin{equation}\label{eq:split}
        T_n\cdots T_1e_i=u_NSe_i+Sw_N .
    \end{equation}
    For fixed $N$ the second term converges as $n\to\infty$ by the induction hypothesis.
    If $u=0$, the first term has norm at most $u_N$.
    If $u>0$, then the diagonal coefficient of $S$ at $i$ is $u_n/u_N\ge u/u_N$, and by \eqref{eq:almostfixed} the first term differs from $u_Ne_i$ by at most
    $$
        \Bigl(1-\frac u{u_N}\Bigr)+\Bigl(1-\Bigl(\frac u{u_N}\Bigr)^p\Bigr)^{1/p}.
    $$
    In both cases the oscillation at infinity of \eqref{eq:split} is bounded by a quantity that tends to zero as $N\to\infty$.
    Hence the product converges at $e_i$.
    Convergence at all $e_i$ and contractivity give strong convergence.

    If $J$ is not well-ordered, there are $j_0>j_1>\cdots$ in $J$.
    The operators $T_k$ given by $T_ke_{j_{k-1}}=e_{j_k}$ and $T_ke_i=0$ for $i\ne j_{k-1}$ belong to $\T_J$, and $T_k\cdots T_1e_{j_0}=e_{j_k}$ does not converge.
\end{proof}

\begin{remark}\label{rem:sup}
    Nonnegativity of the diagonal excludes $T=-I$.
    The condition $p<\infty$ cannot be dropped.
    On $\R^2$ with the maximum norm and the usual order of the coordinates, the maps $T_\pm(u,v)=(\pm v,v)$ are triangular contractions with diagonal $(0,1)$.
    Alternating them at $(0,1)$ gives a divergent sequence.
    Here a vector $ce_i+w$ of norm one can have $c=1$ and $\|w\|=1$, so \eqref{eq:almostfixed} fails.
\end{remark}

Theorem \ref{thm:triangular} reduces the construction of large ranks to a transfer between basis vectors by operators close to the identity.
The following criterion will be used twice.

\begin{lemma}\label{lem:transfer}
    Let $\A$ be a family of linear contractions on a Banach space, all of whose infinite products converge strongly.
    Let $(e_i)_{i\in I}$ be vectors with $\|e_i-e_j\|\ge\Delta$ for $i\ne j$, and let $\rho$ assign an ordinal to each $i\in I$.
    Suppose that for every $i$ and every $\beta<\rho(i)$ there is $j\ne i$ with $\rho(j)\ge\beta$ such that for each $\eta>0$ some word $s$ satisfies $\|se_i-e_j\|<\eta$.
    Then $r_\varepsilon(e_i)\ge\rho(i)$ for all $i\in I$ and $0<\varepsilon<\Delta$.
\end{lemma}

\begin{proof}
    Let $0<2\tau<\Delta-\varepsilon$.
    We show by induction on the ordinal $\gamma$ that $\|z-e_i\|<\tau$ and $\rho(i)\ge\gamma$ imply $r_\varepsilon(z)\ge\gamma$.
    Assume this for all smaller ordinals and let $\beta<\gamma$.
    Take $j$ with $\rho(j)\ge\beta$ and a word $s$ with $\|se_i-e_j\|<\tau-\|z-e_i\|$.
    Then $\|sz-e_j\|<\tau$, so $\|sz-z\|>\Delta-2\tau>\varepsilon$ and $r_\varepsilon(sz)\ge\beta$.
    Hence $r_\varepsilon(z)\ge\beta+1$ for all $\beta<\gamma$, that is, $r_\varepsilon(z)\ge\gamma$.
\end{proof}

We now transfer a unit vector between the axes of $\ell_p^2$.
The key is to move part of the $p$th power of the first coordinate to the second while keeping a chosen vector on the unit sphere.
We then replace each transfer by many repetitions of a smaller one.

\begin{lemma}\label{lem:rotation}
    Let $1\le p<\infty$ and let $f_1,f_2$ be the coordinate vectors of $\ell_p^2$.
    For a contraction $S$ and an integer $m\ge1$ put
    $$
        R_m(S)=I+\frac{S-I}{m}.
    $$
    For each $\eta>0$ there are positive lower triangular contractions $S_1,\ldots,S_N$ on $\ell_p^2$ such that for \emph{every} choice of positive integers $m_1,\ldots,m_N$,
    $$
        \bigl\|R_{m_N}(S_N)^{m_N}\cdots R_{m_1}(S_1)^{m_1}f_1-f_2\bigr\|<\eta .
    $$
\end{lemma}

\begin{proof}
    For $0<s\le t<1$ define $v_s=((1-s)^{1/p},s^{1/p})$ and
    $$
        S_{s,t}\bigl((1-s)^{1/p}u,s^{1/p}v\bigr)
        =\left((1-t)^{1/p}u,t^{1/p}\frac{(t-s)u+sv}{t}\right).
    $$
    This is a positive lower triangular map with $S_{s,t}v_s=v_t$ and $S_{s,s}=I$.
    Convexity of $|\cdot|^p$ gives
    $$
        (1-t)|u|^p+t\left|\frac{(t-s)u+sv}{t}\right|^p
        \le (1-t)|u|^p+(t-s)|u|^p+s|v|^p ,
    $$
    so $S_{s,t}$ is contractive, also over the complex field.

    For any contraction $S$, the convex combination $R=R_m(S)$ is a contraction.
    As $\|R^j-I\|\le j\|S-I\|/m$, telescoping gives
    \begin{equation}\label{eq:repeat}
        \|R^m-S\|=\left\|\frac1m\sum_{j=0}^{m-1}(R^j-I)(S-I)\right\|
        \le\frac12\|S-I\|^2 .
    \end{equation}
    Choose $0<a<b<1$ so that $\|f_1-v_a\|+\|v_b-f_2\|<\eta/2$.
    On $a\le s\le t\le b$ the matrix entries have bounded derivatives in $t$, so $\|S_{s,t}-I\|\le C(t-s)$ for some $C$.
    Divide $[a,b]$ into $N$ equal intervals with endpoints $t_0,\ldots,t_N$ and put $S_i=S_{t_{i-1},t_i}$.
    The product $S_N\cdots S_1$ sends $v_a$ to $v_b$.
    Since all factors are contractions, replacing each $S_i$ by $R_{m_i}(S_i)^{m_i}$ changes the product in norm by at most
    $$
        \frac12\sum_{i=1}^N\|S_i-I\|^2\le\frac{C^2(b-a)^2}{2N}
    $$
    by \eqref{eq:repeat}.
    Choosing $N$ so that this is less than $\eta/2$ proves the assertion.
\end{proof}

The next estimate controls the powers of each map used in the transfer.

\begin{lemma}\label{lem:variation}
    If $B$ is a positive lower triangular contraction on $\ell_p^2$, $1\le p<\infty$, then
    $$
        \sum_{n=0}^\infty\|B^{n+1}-B^n\|\le4 .
    $$
\end{lemma}

\begin{proof}
    Write
    $$
        B=\begin{pmatrix}a&0\\c&b\end{pmatrix},\qquad
        B^n=\begin{pmatrix}a^n&0\\h_n&b^n\end{pmatrix}.
    $$
    All entries lie in $[0,1]$ by positivity and contractivity.
    We have $h_0=0$ and $h_{n+1}=bh_n+ca^n$, so
    $$
        h_{n+2}-h_{n+1}=b(h_{n+1}-h_n)-c(1-a)a^n .
    $$
    Once a difference is nonpositive, all later differences are nonpositive.
    Thus $(h_n)$ has total variation at most two, and each diagonal entry has total variation at most one.
    Summing the three bounds suffices since the matrix units have norm one.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:identity}]
    Let $J=[0,\alpha]$ in the ordinal order and work on $\ell_p(J)$.
    If $\alpha=0$, take $T_k=I$ and $e=e_0$.
    Henceforth let $\alpha>0$.
    For every triple $(i,j,l)$ with $j<i\le\alpha$ and $l$ a positive integer apply Lemma \ref{lem:rotation} with $\eta=1/l$ on the ordered pair $f_1=e_i$, $f_2=e_j$.
    Extend each factor by the identity on the remaining coordinates.
    These extensions belong to $\T_J$ since $j<i$.
    Enumerate all occurrences of factors in these finite lists as $(S_k)_{k\ge1}$.
    Choose positive integers $m_k$ with $2/m_k\le\min\{\theta_k,2^{-k^2}\}$ and put $T_k=R_{m_k}(S_k)$.
    Each $T_k$ is positive, belongs to $\T_J$ and differs from $I$ only on its two coordinates.
    We have $\|T_k-I\|\le2/m_k$, and Lemma \ref{lem:variation} on those coordinates gives the last bound in \eqref{eq:powers}.
    Theorem \ref{thm:triangular} gives strong convergence of every infinite product.

    In each list use $T_k$ successively $m_k$ times in place of its factor $S_k$.
    Lemma \ref{lem:rotation} ensures that the resulting word sends $e_i$ within $1/l$ of $e_j$, regardless of the choices of the $m_k$.
    Lemma \ref{lem:transfer} with $\rho(i)=i$ and $\Delta=2^{1/p}$ gives the result for $e=e_\alpha$.
\end{proof}

\begin{remark}
    The same lower bounds hold for the image of a smooth curve of operators.
    Take a smooth function $\phi$ with compact support in $(0,1)$, values in $[0,1]$ and maximum one.
    Rescale it to each interval $(1-2^{1-k},1-2^{-k})$, $k\ge1$, obtaining $\phi_k$.
    On this interval put $T(t)=I+\phi_k(t)(T_k-I)$ and put $T(t)=I$ elsewhere on $[0,1]$.
    For each order $d\ge0$ the $d$th derivative of $T(t)-I$ on the interval has norm at most $\|\phi^{(d)}\|_\infty 2^{kd-k^2}$.
    Hence the curve is smooth in operator norm even at $1$.
    Its compact image contains all $T_k$ and lies in $\T_J$, and Lemma \ref{lem:variation} still applies on each pair of coordinates.
    For $1<p<\infty$ one can restrict these maps to the weakly compact positive part of the unit ball, since it is invariant and contains $e_\alpha$.
\end{remark}

\begin{proof}[Proof of Theorem \ref{thm:commuting}]
    Take $\F=\F_\alpha$ from Lemma \ref{lem:families}, on a set $L$ which may be assumed countable, and consider $\ell_1(\F)$.
    For $a\in L$ let $P_ae_Q=e_{Q\cup\{a\}}$ if $Q\cup\{a\}\in\F$, and $P_ae_Q=0$ otherwise.
    Then $\|P_a\|\le1$ and $P_a^2=P_a$.
    Since $\F$ is closed under subsets, $P_aP_be_Q$ equals $e_{Q\cup\{a,b\}}$ or zero according to whether $Q\cup\{a,b\}\in\F$, so the operators commute.
    If $L=\varnothing$, then $\alpha=0$ and we may take all $T_k=I$ with $e=e_\varnothing$.
    Otherwise enumerate $L$ as $\{a_k\}$, with repetitions if necessary.
    Put
    $$
        T_k=(1-t_k)I+t_kP_{a_k},\qquad 0<t_k\le\min\{\theta_k/2,2^{-k}\}.
    $$
    These are commuting positive contractions with $\|T_k-I\|\le2t_k\le\theta_k$.
    Moreover $T_k\to I$ in norm and $T_k^n=P_{a_k}+(1-t_k)^n(I-P_{a_k})$ by idempotence.
    Thus the variation of its powers is $\|I-P_{a_k}\|\le2$.

    Well-order $\F$ by increasing $\rho_\F$, breaking ties by a fixed enumeration of $\F$.
    If $Q\subsetneq Q'\in\F$, then $\rho_\F(Q')<\rho_\F(Q)$, so $Q'$ precedes $Q$.
    Therefore $T_k\in\T_\F$, with diagonal entries $1-t_k$ and $1$, and Theorem \ref{thm:triangular} with $p=1$ gives convergence of all infinite products.
    If $a_k\notin Q$ and $Q\cup\{a_k\}\in\F$, then $T_k^ne_Q\to P_{a_k}e_Q=e_{Q\cup\{a_k\}}$ as $n\to\infty$.
    Adding the points of $Q'\setminus Q$ one after another, we see that words in the $T_k$ send $e_Q$ arbitrarily close to $e_{Q'}$ whenever $Q\subsetneq Q'\in\F$.
    Lemma \ref{lem:transfer} with $\rho=\rho_\F$ and $\Delta=2$ yields $r_\varepsilon(e_\varnothing)\ge\alpha$ for $\varepsilon<2$.
\end{proof}

\section{Questions}

The following problems seem natural after the results above.

\begin{question}
    Let $T_k$ be commuting linear contractions on a Hilbert space with $\|T_k-I\|\to0$, and suppose that all infinite products converge strongly.
    Is there a fixed $\varepsilon>0$ for which $r_\varepsilon(e)$ can be arbitrarily large among countable ordinals as the family and the unit vector $e$ vary in a separable Hilbert space?
\end{question}

The planar transfers in Lemma \ref{lem:rotation} need not commute.
The commuting construction in Theorem \ref{thm:commuting} uses the $\ell_1$ norm to keep the projections $P_a$ contractive.

\begin{question}
    Which ordinals are exact values of $r_\varepsilon$ for norm compact families of linear contractions on a separable Hilbert space with strongly convergent infinite products?
\end{question}

\begin{question}
    Let $\A$ be a finite family of nonexpansive self-maps of a compact metric space, all of whose trajectories converge.
    Is there a bound on the number of steps of size $\varepsilon$ in terms of the number of maps, covering numbers of the space and the corresponding bounds for proper subfamilies and for finitely many scales?
\end{question}

Theorem \ref{thm:compact} contains the number $\delta$, which our proof obtains by contradiction.

\end{document}